\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\dd}{\,\mathrm d}
\title{Finite-Source Aliases and Sharp Patch Stability\\in Wave-Optics Thin Lensing}
\ifdefined\AnonymousBuild
\author{}\hypersetup{pdfauthor={}}
\else
\author{Lin Tao\\[2pt]\small Independent Researcher, Shanghai, China\\
\small\href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}\\
\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\hypersetup{pdfauthor={Lin Tao}}
\fi
\hypersetup{pdftitle={Finite-Source Aliases and Sharp Patch Stability in Wave-Optics Thin Lensing}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
At any finite design of same-redshift calibrated point sources, two
distinct nonnegative compact thin lenses can have exactly the same
complex wave amplification at every positive frequency. Their projected
masses and exterior potentials agree. At an extra preselected source
their geometrical data still coincide, but their diffraction differs
with a nonzero leading contrast of order $w^{k+2}$ for $k$ monitored
sources. The construction implements a parity switching pattern in
an exact continuum Newton potential, without a mass sheet, coordinate
rescaling, intensity restriction, or Born approximation. In contrast,
one fixed positive frequency on a bounded open source rectangle
suffices for exact uniqueness under a common absolute exterior
potential. For fixed $H^s$ density budget and deterministic complex
$L^2$ data noise $\delta$, the minimax density error on that rectangle
has sharp order
$(\log(1/\delta)/\log\log(1/\delta))^{-s}$.
The matching lower bound is realized by nonnegative lenses sharing
the same mass and exterior potential.
\end{abstract}

\section{Fixed model and result}
Use the scalar single-plane weak-field thin-lens model, at one
source redshift and fixed angular and time calibrations. In
dimensionless angular coordinates, for convergence $\kappa$ write
\[
 \psi(x)=\frac1\pi\int\kappa(z)\log|x-z|\,\dd^2 z,\qquad
 \Delta\psi=2\kappa,\qquad T_y(x)=|x-y|^2/2-\psi(x) .
\]
Use the calibrated absolute phase and the Abel boundary value
\[
 F_\kappa(w,y)=\lim_{\eta\downarrow0}\frac{w+i\eta}{2\pi i}
     \int_{\mathbb R^2}\exp[i(w+i\eta)T_y(x)]\,\dd^2x,\qquad w>0 .
\]
This fixes the same normalization for both lenses, with $F_0=1$.

\begin{theorem}
For any finite nonempty distinct $y_1,\ldots,y_k$ and extra prescribed
$y_*$ different from them there exist smooth compactly supported
nonnegative $\kappa_\pm$ of equal positive mass and identical
exterior potential, not related by a Euclidean similarity, such that
$F_+(w,y_j)=F_-(w,y_j)$ for all $w>0$ and all $j$.
All listed sources, including $y_*$, have the same unique nondegenerate
geometrical image with identical Fermat functions near it. At $y_*$
the contrast is $C_*w^{k+2}+O(w^{k+3})$ with $C_*\ne0$. In particular
it is not identically zero on any open positive-frequency interval.
\end{theorem}

\section{Real positive compact lenses}
Choose a center $c$ different from every listed location and off all
lines through $y_*$ and $y_j$. Put $u=x-c$ and $q=y-c$.
Choose smooth radial $\kappa_0$ equal to $1$ on $r=|u|\le1$,
strictly decreasing on $1<r<2$, and zero on $r\ge2$. Its Newton
potential is $\psi_0(c)+|u|^2/2$ in the core and $M\log r$ beyond
$r=2$, with $M=\pi^{-1}\int\kappa_0>0$, by radial integration and
the circular average of the logarithm.

Choose $v_j\ne0$ perpendicular to $y_j-c$ with length $4^{1-j}/16$.
The subset sums $a_E=\sum_{j\in E}v_j$ are distinct by the
dominance of the earliest nonzero term in any difference; all lie
in $r<1/10$. Fix small $\rho>0$ so their radius-$2\rho$ disks
are disjoint and in $r<1/5$. Use one nonzero nonnegative smooth
bump $b$ supported in $|\xi|\le\rho$. Let
$Q(\xi)=\lambda|\xi|^2\chi(\xi)/2$ for a smooth cutoff equal to
one on this support and zero at radius $2\rho$, with $\lambda>0$.
Take $P(u)$ to be two common small radial marker bumps inside
$1/5<r<1$, in disks with disjoint radial ranges and nonparallel
center vectors. Each marker may be proportional inside its disk
to $\exp[-1/(1-|\xi|^2/d^2)]$ and zero outside; its Laplacian
has the full closed disk as support by analyticity and nontriviality
inside. Set
\[
 \psi_\pm(c+u)=\psi_0(c+u)+P(u)-\sum_E Q(u-a_E)
       +h\sum_{(-1)^{|E|}=\pm1}b(u-a_E),\qquad h>0.
\]
Choose the three correction amplitudes so their Laplacian norm
is less than one in either model and their net gradient norm
is less than $\frac12\min_y|y-c|$, the minimum over listed sources.
They are compatible open conditions. One may also take
$h\|\Delta b\|_\infty<\lambda$: within an actual bump patch
$\kappa_\pm=1-\lambda$ plus at most $\lambda/2$, which is
strictly subcritical despite the reference core at unity.

Each correction $p$ is a compact smooth potential.
Distributional integration by parts against $\log|x-z|$ gives
$\psi_{\Delta p/2}=p$ exactly, since $\Delta\log|x|=2\pi\delta_0$.
Consequently the displayed potentials are the actual Newton
potentials of $\kappa_\pm=\kappa_0+\Delta(\psi_\pm-\psi_0)/2$.
They are nonnegative (strictly positive on the modified core),
have unchanged total mass, and agree identically outside the
support including the additive gauge. The common outer support disk
fixes center and size under a similarity; the marker disks in
different radial bands, relative to the same radial baseline,
fix two independent center vectors. Thus a purported similarity
must be the identity. The differing parities are genuinely distinct
since $\Delta b$ is not identically zero. A nontrivial global mass
sheet is excluded by compact support.

\section{Common geometric images}
In the core the Fermat gradient is $-q$ plus the small smooth
correction and does not vanish for any listed source.
Outside, let $\bar\kappa(r)=2r^{-2}\int_0^r s\kappa_0(s)\,\dd s$
and $f(r)=r(1-\bar\kappa(r))$. The lens equation is
$q=f(r)\widehat u$. On $r>1$, $f(1)=0$,
$f'(r)=1-2\kappa_0(r)+\bar\kappa(r)\ge1-\kappa_0(r)>0$,
and $f(r)\to\infty$. There is one exterior image, with
Hessian eigenvalues $f'(r)$ and $f(r)/r$, both positive.
Both models coincide near it. It is also the first arrival,
since the delay grows at infinity and there is no other stationary
point. Hence a common first-arrival phase resetting, if performed,
would preserve the comparison.

\section{Exact diffraction factor and extra-source contrast}
For $\operatorname{Im}z>0$ the Fresnel integral converges
absolutely. On a sufficiently large radial tail, uniformly in angle,
$T_y=r^2/2-r|q|\cos\theta-M\log r+|q|^2/2$ and $T_r\ge r/2$.
Substitute $t=T_y(r,\theta)$ on each ray. The radial measure has
factor $g=r/T_r=O(1)$ with $\partial_tg=O(r^{-3})$, integrable
in $t$. Integration by parts gives a finite boundary term and
an absolutely integrable derivative term; taking the Abel limit
then follows by dominated convergence there and in the compact
interior. The difference of the two integrands is compact already
before taking the limit.

With $C_y=|q|^2/2-\psi_0(c)$ and
\[
 G(w,q)=\int_{|\xi|\le\rho}
   e^{iw[Q(\xi)-q\cdot\xi]}(e^{-iwhb(\xi)}-1)\,\dd^2\xi ,
\]
each patch contributes the same $G$ multiplied by its parity and
its shift phase. Thus exactly
\[
 F_+(w,y)-F_-(w,y)
 =\frac{w}{2\pi i} e^{iw C_y}G(w,q)
                         \prod_{j=1}^k(1-e^{-iwq\cdot v_j}).
\]
At $y_j$ the corresponding factor vanishes for every frequency.
At $y_*$ all $q_*\cdot v_j$ are nonzero by the center choice and
$G=-ihw\int b+O(w^2)$. The coefficient is
\[
 C_*=-\frac{i^k h\int b}{2\pi}\prod_{j=1}^k(q_*\cdot v_j)\ne0 .
\]
The compact contrast is entire in $w$ and cannot vanish on an
open interval. The low-frequency separation is at least
$|C_*|w^{k+2}/2$ eventually, but this is not a uniform sensitivity
guarantee in the source layout or the number of sources.

\section{A sufficient uniqueness condition with common exterior}
\begin{corollary}
Assume a common exterior potential in the same absolute phase convention.
If complex amplifications agree on a frequency interval at each point
of a source set $Y$ not contained in the zero set of any nonzero real
polynomial, the lens convergences agree.
\end{corollary}
\begin{proof}
On a disk $D$ containing the potential contrast set
$S_\pm=|x|^2/2-\psi_\pm$. Removing the common explicit prefactor
from the compact difference gives an entire comparison in frequency.
Its coefficients are proportional to
\[
 P_n(y)=\int_D[(S_+-y\cdot x)^n-(S_--y\cdot x)^n]\,\dd^2x .
\]
Each vanishes on $Y$ and has degree at most $n-1$, so vanishes
identically. The degree-$m$ homogeneous part of $P_{m+1}$
is $(m+1)(-1)^m\int_D(S_+-S_-)(y\cdot x)^m\,\dd^2 x$.
Thus all polynomial moments of the contrast vanish. Polynomial
density on the disk implies equality, and so does the Laplacian
for the convergences.
\end{proof}
An open $Y$ suffices, but accumulation alone does not: a circle
is still algebraic. The corollary is not a classification or a
stability result.

\section{Sharp stability on a bounded open source patch}
\label{sec:patch}

Fix one frequency $w>0$ and one nonempty bounded open rectangle
$Y\subset\mathbb R^2$ of source positions. The two real components of
$F_\kappa(w,\cdot)$ are observed on $Y$ in the same absolute phase
convention as above. Fix a closed disk $K$ and a reference lens
$\kappa_{\rm ref}\in C_c^\infty(\mathbb R^2)$ supported in $K$,
nonnegative everywhere and at least $m_0>0$ on an interior square.
An archived-type radial plateau lens suffices. The admissible lenses
are smooth, nonnegative, supported in $K$, obey
$\|\kappa-\kappa_{\rm ref}\|_{H^s(\mathbb R^2)}\le M$ for fixed
$s>0$ and $M>0$, and have the \emph{same absolute Newton potential}
as the reference on $\mathbb R^2\setminus K$.
The same conclusions hold with an absolute $H^s$ cap if the
reference has strict slack. All lenses in either class have common
logarithmic mass coefficient.

For deterministic complex data error $\|e\|_{L^2(Y)}\le\delta$,
set
\[
 \mathcal E_s(\delta)=
 \inf_{\Phi}\ \,\sup_{\kappa,\,\|e\|_{L^2(Y)}\le\delta}
    \|\Phi(F_\kappa(w,\cdot)+e)-\kappa\|_{L^2(\mathbb R^2)}.
\]
The loss concerns physical convergence, not recovered screen phase.
Reference units for data and target are fixed.

\begin{theorem}\label{thm:patch}
For the above class and data, the lens is unique at zero noise.
There are constants $c,C,\delta_0>0$, depending on the fixed setup,
such that, for $0<\delta<\delta_0$,
\[
 c\left(\frac{\log(1/\delta)}{\log\log(1/\delta)}\right)^{-s}
 \le \mathcal E_s(\delta)
 \le
 C\left(\frac{\log(1/\delta)}{\log\log(1/\delta)}\right)^{-s}.
\]
\end{theorem}

\begin{proof}
\emph{Exact reduction.}
Write $p_j=\psi_{\kappa_j}-\psi_{\kappa_{\rm ref}}$,
$S_0=|x|^2/2-\psi_{\kappa_{\rm ref}}$, and
$f=e^{iwS_0}(e^{-iwp_1}-e^{-iwp_2})$.
Both potentials $p_j$ and the phase contrast $f$ are supported in
$K$ by the common exterior condition. For the Fourier convention
$\widehat f(\xi)=\int e^{-i\xi\cdot x}f(x)\,\dd^2x$,
the difference in the compact integrands gives exactly
\begin{equation}\label{eq:patch-fourier}
 F_{\kappa_1}(w,y)-F_{\kappa_2}(w,y)
 =\frac{w}{2\pi i}e^{iw|y|^2/2}\widehat f(wy).
\end{equation}
There is no linearization or Abel tail in this difference. In
dimension two its $L^2(Y)$ norm is
$(2\pi)^{-1}\|\widehat f\|_{L^2(wY)}$.
If this norm vanishes, the entire Fourier transform of a compact
contrast vanishes on a real open rectangle, hence everywhere by
real analyticity. Thus $e^{-iw(p_1-p_2)}=1$. The continuous
difference $p_1-p_2$ has values in $(2\pi/w)\mathbb Z$ and is zero
outside $K$, so it vanishes and the densities agree.

\emph{Uniform upper bound.}
Poincar\'e on a larger fixed ball and
$\|\nabla p_j\|_2^2=-\int p_j\Delta p_j$ imply
$\|p_j\|_2\le C\|\Delta p_j\|_2$. The Fourier elliptic estimate
and $\Delta p_j=2(\kappa_j-\kappa_{\rm ref})$ give
$\|p_j\|_{H^{s+2}}\le CM$. The $H^{s+2}(\mathbb R^2)$ algebra
estimate and the exponential series (with the constant subtracted)
then give $\|f\|_{H^{s+2}}+\|f\|_1\le C$. In applying the
smooth multiplier $e^{iwS_0}$, insert a fixed cutoff equal to one
on $K$.

Take a closed rectangle $Q$ with nonempty interior and center $\xi_0$
inside $wY$, and suppose $\|\widehat f\|_{L^2(Q)}\le\varepsilon$.
Taylor expansion about $\xi_0$ to total degree $N-1$ gives a
polynomial $P$; its error is bounded by $C(C/N)^N$ on $Q$ and
$C(CR/N)^N$ on $B_R$ for $R\ge2+|\xi_0|$. Indeed for real $\xi$
the exponential remainder inside the Fourier integral has modulus
at most $(|x|\,|\xi-\xi_0|)^N/N!$, and $x\in K$.
The tensor Legendre expansion of $P$ on $Q$ contains only
$j_1+j_2<N$. By the Legendre recurrence, each normalized product
on $B_R$ is at most $CN(CR)^{j_1+j_2}$ after the fixed affine
rescaling of $Q$. Cauchy--Schwarz over at most $N^2$ indices gives
$\|P\|_{L^\infty(B_R)}\le CN^2(CR)^N\|P\|_{L^2(Q)}$. Combining
the Taylor and continuation bounds yields
\begin{equation}\label{eq:patch-poly}
 \|\widehat f\|_{L^\infty(B_R)}
 \le CN^2\bigl((CR)^N\varepsilon+(CR/N)^N\bigr).
\end{equation}
With $D=\log(1/\varepsilon)$, take $R=c_1D/\log D$ and
$N=\lceil A_1R\rceil$, where fixed $A_1$ is large and fixed
$c_1>0$ subsequently small. The Taylor term is exponentially small
in $R$, and the amplified data term exponentially small in $D$.
The low-frequency $H^2$ Fourier norm is bounded by $CR^3$ times
\eqref{eq:patch-poly}; the high-frequency norm is at most
$CR^{-s}$ by the $H^{s+2}$ bound. Therefore
$\|f\|_{H^2}\le C(D/\log D)^{-s}$.

To recover the correct phase difference, multiply $f$ by
$e^{iwp_2-iwS_0}$, again with a fixed cutoff equal to one on $K$.
For $g=e^{-iw(p_1-p_2)}-1$, this gives
$\|g\|_{H^2}\le C\|f\|_{H^2}$. For small enough data error the
series for $\log(1+g)$ converges in the $H^2$ algebra and has norm
at most $C\|g\|_{H^2}$. The difference
$-iw(p_1-p_2)-\log(1+g)$ is continuous, lies in
$2\pi i\mathbb Z$ and is zero outside $K$, fixing the branch
without assuming that the individual phases are small. The density
difference is then bounded by $C\|f\|_{H^2}$ in $L^2$.
For any allowed noisy observation one can select any admissible fit
within $\delta$; its prediction is within $2\delta$ of the true
prediction. This gives the minimax upper bound.

\emph{Matching admissible lenses.}
For $n\ge2$ place $4n^2$ disjoint real smooth bumps
$\phi_j(x)=\phi((x-x_j)/h_n)$ inside the positive square, with a
fixed nonzero profile $\phi$ and $h_n\asymp n^{-1}$.
Impose the complex linear moment conditions on real coefficients
\begin{equation}\label{eq:patch-moments}
 \sum_j a_j\int e^{iwS_0(x)} x^\beta\phi_j(x)\,\dd^2x=0,
 \qquad |\beta|<n.
\end{equation}
There are at most $n(n+1)$ real constraints. In the intersection
of the nullspace with $[-1,1]^{4n^2}$ choose an extreme point.
At least $4n^2-\operatorname{rank}$ coordinates have modulus one:
otherwise a nonzero nullspace direction vanishing on all active
coordinates would allow both small signed variations. Hence
$\sum_j a_j^2\asymp n^2$ while $|a_j|\le1$.
For a fixed small $c_0>0$ set
\[
 q_n=c_0 n^{-s-2}\sum_j a_j\phi_j,qquad
 u_n=w^{-1}\arcsin(q_n).
\]
Disjoint bump scaling gives
$\|\Delta q_n\|_2\asymp c_0 n^{-s}$ and
$\|\partial^\gamma q_n\|_\infty
 \le C_\gamma c_0 n^{|\gamma|-s-2}$.
It also gives $\|q_n\|_{H^{s+2}}\le Cc_0$, by interpolation of
the adjacent integer derivative estimates for noninteger $s$.
The arcsine power series in the same algebra controls $u_n$
uniformly in $H^{s+2}$. In addition
\[
 w\Delta u_n=(1-q_n^2)^{-1/2}\Delta q_n+
                  q_n(1-q_n^2)^{-3/2}|\nabla q_n|^2.
\]
Its difference from $\Delta q_n$ is
$O(c_0^3 n^{-3s-4})$ in $L^2$, by the disjoint-bump derivative
bounds. Hence $\|\Delta u_n\|_2\gtrsim n^{-s}$ and
$\|\Delta u_n\|_\infty\le Cc_0 n^{-s}$.

Now take the actual lenses
$\kappa_\pm=\kappa_{\rm ref}\pm\Delta u_n/2$.
The compact Poisson identity from the finite-design proof gives
their exact Newton potentials
$\psi_{\kappa_{\rm ref}}\pm u_n$ and unchanged mass and exterior.
Both lenses are nonnegative and meet the same cap when $c_0$ is
small, while $\|\kappa_+-\kappa_-\|_2=\|\Delta u_n\|_2$.
Their \emph{nonlinear} phase contrast is precisely
$-2i e^{iwS_0}\sin(wu_n)=-2i e^{iwS_0}q_n$, so all moment
cancellations \eqref{eq:patch-moments} apply to the actual data,
not just to a first variation. Taylor expansion of
$e^{-i\xi\cdot x}$ on the bounded $wY$ gives
\[
 \|F_{\kappa_+}(w,\cdot)-F_{\kappa_-}(w,\cdot)\|_{L^2(Y)}
 \le C\|q_n\|_1 C_2^n/n!
 \le \exp[-n\log n+Cn].
\]
For $n=\lceil2\log(1/\delta)/\log\log(1/\delta)\rceil$ this
distance is at most $2\delta$ for all sufficiently small $\delta$.
The midpoint data are feasible for both lenses, so the minimax
error is at least half their density separation. This proves the
lower bound.
\end{proof}

The upper continuation step belongs to the established scalar
finite-Fourier problem. In particular, the explicit parameter in
Isaev--Novikov \cite[Thm.~3.1 and Sec.~6.1]{isaev-cheb} can be
tuned with $\tau=1-1/\log D$ to give the scalar upper scale
$D/\log D$; their prolate formulation displays this scale directly
in the one-dimensional bound \cite[Thm.~3.1]{isaev-prolate}.
The contribution here is the matching density lower bound within
the \emph{physical nonlinear} thin-lens class, together with
phase-branch control and the two-derivative density loss.
It does not assign a noise modulus to finitely many source
positions, where the exact aliases above persist.

\section{Scope and precedents}
Meena \cite{meena} expresses the amplification in terms of the
area distribution of delay values and gives a detectable local
redistribution. Here the area distribution agrees despite the
changes for every monitored source; the comparison qualifies a
universal extrapolation rather than contesting that example.
Geometrical compensated monopoles \cite{lies} and global wave-optics
invariance transformations \cite{chen} differ from the exact
calibrated complex equality constructed here. The parity switching
mechanism comes from finite-direction discrete tomography
\cite{gard}; the result is its physical nonlinear realization in
a continuum Poisson lens. Low-frequency density effects are also
prior \cite{tanaka}; our coefficient is the contrast after prescribed
cancellations at the calibrated sources. Theorem~\ref{thm:patch}
concerns the specified single-frequency continuum patch and common
absolute exterior, not uncalibrated phases or intensity-only data.
Neither universal detector sensitivity nor priority is claimed.
We do not address unequal redshifts, multiple planes, source
extent, finite thickness, or tensor corrections.
\section*{AI and data disclosures}
The author formulated the research questions and directed the research.
The AI assistant carried out the research and drafted most of the manuscript under the author's direction.
The author personally checked and understood some, but not all, parts of the work.

No external datasets were used or generated. The model assumptions and inputs are specified in the article.

\end{document}